\documentclass[11pt,reqno]{amsart}
\newcommand*{\ReplayURL}{https://doi.org/10.5281/zenodo.25676657}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[letterpaper,textwidth=6.35in,textheight=9.15in,centering]{geometry}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {1.1\baselineskip plus 3pt minus 2pt}{.40\baselineskip}%
  {\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {.75\baselineskip plus 2pt minus 1pt}{.25\baselineskip}%
  {\normalfont\bfseries\raggedright}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{\z@}%
  {.55\baselineskip plus 2pt minus 1pt}{.15\baselineskip}%
  {\normalfont\itshape\raggedright}}
\makeatother
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdfauthor={Richard Wang},
  pdfkeywords={Tur\'an density, extremal graph theory, flag algebra},
  pdftitle={The Tur\'an density of K\unichar{8325}\unichar{8317}\unichar{8308}\unichar{8318} is 11/16}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\K}{K_5^{(4)}}
\newcommand{\E}{\mathbb E}
\newcommand{\eqtypes}{\mathcal E}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\code}[1]{\texttt{#1}}

\title{The Tur\'an density of \(\K\) is \(11/16\)}
\author[\relax]{\small\NoCaseChange{Richard Wang}\\%
  \footnotesize\NoCaseChange{Email: \href{mailto:me@richardwa.ng}{me@richardwa.ng}}}
\date{}

\begin{document}
\raggedbottom
\begin{abstract}
We prove Sidorenko's conjecture that the Tur\'an density of the
complete \(4\)-uniform hypergraph on five vertices is \(11/16\).
Equivalently, the minimum density of a family of four-sets covering
all five-sets tends to \(5/16\). The proof uses a flag algebra
inequality on eight vertices, verified exhaustively in integer
arithmetic using a squared-distance identity for overlapping
seven-vertex covers. Sampling with replacement gives an explicit
density bound for every \(n\ge5\). We also deduce stability for
covers of density close to \(5/16\).
\end{abstract}
\maketitle

\section{Introduction}

Let \(\K\) be the complete \(4\)-uniform hypergraph on five vertices.
Let \(\mathrm{ex}(n,\K)\) be the maximum number of edges in a
\(4\)-uniform hypergraph on \(n\) vertices containing no copy of
\(\K\). The Tur\'an density of \(\K\) is
\[
        \pi(\K)=\lim_{n\to\infty}
                 \frac{\mathrm{ex}(n,\K)}{\binom n4}.
\]
Giraud's construction \cite{giraud} gives \(\pi(\K)\ge 11/16\).
Sidorenko \cite[Conjecture~7]{sid95} conjectured that Giraud's
lower bound is sharp.
Recent work using flag algebras has brought the upper bound
closer to \(11/16\) \cite{correa,pullagurla}.

\begin{theorem}\label{thm:main}
The Tur\'an density of \(\K\) is \(\pi(\K)=11/16\).
\end{theorem}

For a \(4\)-uniform
hypergraph \(H\) on \(V\), let \(D=\binom V4\setminus E(H)\) and,
for \(X\subseteq V\), let \(D[X]=D\cap\binom X4\).
For a five-set \(X\), let \(c_D(X)=|D[X]|\). Then \(X\) spans
\(5-c_D(X)\) edges of \(H\). Thus \(H\) is \(\K\)-free if and only
if every five-set contains at least one member of \(D\). We call
such a family \(D\) a \emph{cover}.

For a cover \(D\) on \(n\) vertices, let \(d(D)=|D|/\binom n4\)
be its density and let \(T(n,5,4)\) be the minimum size of such a
cover. The edge density of \(H\) is \(1-d(D)\). Because
\begin{equation}\label{eq:complement}
   \frac{\mathrm{ex}(n,\K)}{\binom n4}
        =1-\frac{T(n,5,4)}{\binom n4},
\end{equation}
the conjecture is equivalent to the assertion that the
minimum cover density tends to \(5/16\).

Let \(p(D)\) be the proportion of five-sets \(X\) with
\(c_D(X)\in\{2,4\}\). A cover is \emph{odd} if \(p(D)=0\).
Kalai \cite{kalai} conjectured that an odd cover attains
\(T(n,5,4)\) for every \(n\).
Mackey \cite[Theorem~1.1 and Lemma~4.1]{mackey} proved that the
minimum density of odd covers tends to \(5/16\). His eight-vertex
certificate has the same 72 equality types as ours. We extend the
bound to arbitrary covers, allowing \(c_D(X)=2\) or \(4\).

Two difficulties arise for arbitrary covers. First, the natural
reduction to an odd cover can increase density. For each vertex \(v\),
there is a unique odd cover \(D_v\) agreeing with \(D\) on all four-sets
through \(v\). If \(N_j\) counts the five-sets containing \(j\) members
of \(D\), then
\(\sum_v(|D_v|-|D|)=N_2-3N_4\), as shown in
Section~\ref{sec:stability}. For instance, if \(D\) consists of two
four-sets on five vertices and \(v\) lies in both, then \(D_v\) must
add a third four-set.

Second, for arbitrary covers, a direct scan of all families of four-sets
on eight vertices would examine about \(2^{70}/8!\approx 3\times 10^{16}\)
types up to relabelling before testing the cover condition.
Section~\ref{sec:check} uses seven-vertex deletions to prune the search
for eight-vertex covers with low scores.

\begin{theorem}\label{thm:finite}
For every cover \(D\) on \(n\ge5\) vertices,
\begin{equation}\label{eq:main}
 d(D)\ge F_n+\left(1-\frac4n\right)\frac{p(D)}{10^7},
\end{equation}
where
\[
 F_n=\frac12-\frac{3n^3}{16(n-1)(n-2)(n-3)}
    =\frac5{16}-\frac{9}{8n}+O(n^{-2}).
\]
\end{theorem}

\begin{theorem}\label{thm:stability}
For a cover \(D\) on \(n\ge5\) vertices, let
\(\Delta=\max\{d(D)-5/16,0\}+1/n\). Changing an \(O(\sqrt\Delta)\)
fraction of the four-set memberships of \(D\) suffices to obtain a
cover from Giraud's construction.
\end{theorem}

\subsection{Giraud's construction}\label{sec:giraud}
We use the matrix form of Giraud's construction \cite{giraud},
with arbitrary part sizes as in \cite[Section~2]{sid21}.
Split the vertices into two parts indexing the rows and columns of a
binary matrix. Table~\ref{tab:giraud} gives the membership rule and
the probabilities when the parts and bits are chosen independently
and uniformly.

\begin{table}[ht]
\centering
\caption{Four-set membership in Giraud's construction.}\label{tab:giraud}
\begin{tabular}{@{}clcc@{}}
\toprule
Split & Membership rule & Split probability & Conditional membership \\
\midrule
\(4+0\) & Always included & \(2/16\) & \(1\) \\
\(3+1\) & Always omitted & \(8/16\) & \(0\) \\
\(2+2\) & Even sum in the \(2\times2\) submatrix & \(6/16\) & \(1/2\) \\
\bottomrule
\end{tabular}
\end{table}

A five-set split \(5+0\) or \(4+1\) contains five members of \(D\)
or one, respectively. For a \(3+2\) split, take the larger part to
index the rows, transposing the matrix if needed. Each pair of
rows gives a member of \(D\) exactly when the two row sums have
the same parity. For example, the top two rows below give the
only such pair.
\[
 \begin{pmatrix}
  0&0\\
  1&1\\
  0&1
 \end{pmatrix}
 \qquad
 \begin{array}{l}
  \text{even row sum}\\
  \text{even row sum}\\
  \text{odd row sum}
 \end{array}
\]
With three rows, either all three parities agree or exactly two do,
giving three members of \(D\) or one. Thus every choice of parts
and bits gives an odd cover.

For a \(2+2\) four-set, once three entries are fixed, exactly one
value of the fourth gives an even sum. Summing the contributions
in Table~\ref{tab:giraud} gives
\[
    \E[d(D)]=\frac{2}{16}+\frac{6}{16}\cdot\frac12=\frac5{16}.
\]
Some choice satisfies \(d(D)\le5/16\). Equation~\eqref{eq:complement}
then gives Giraud's lower bound.

\subsection{Proof strategy}
We subtract a sum of flag squares from the density of an eight-vertex
cover. We show that the result is at least \(5/16\) on every such
cover, with a strict improvement outside the 72 equality types.
Sampling distinct vertices transfers this inequality with an
\(O(1/n)\) error, which suffices for Theorem~\ref{thm:main}.
Section~\ref{sec:average} also samples with replacement to get the
explicit bound in Theorem~\ref{thm:finite}. Random reversals at
triples preserve the covering property when labels repeat and
make the finite correction explicit.

The verification in Section~\ref{sec:check} expresses the score in
terms of the seven-vertex deletions and squared distances between
their flag vectors. Fixing one deletion gives a lower bound for
every partial extension. Section~\ref{sec:equality} explains the
forced equalities and how we used them to obtain a rational
certificate from a numerical solution.

\section{From large covers to eight vertices}\label{sec:average}

\subsection{Flags and flag squares}\label{sec:flags}
We use flag algebras to compare two induced covers that share a
labelled set of vertices. See Razborov \cite{razborov} for the
general theory and \cite{wangthesis} for an introduction.

Choose \(r\) vertices as the \emph{root} \(R\) and order them
as described in Appendix~\ref{app:words}.
For a set \(I\) of \(\ell_r\) additional vertices, the \emph{flag}
on \(R\cup I\) records the induced cover with the root vertices
labelled in order and \(I\) unlabelled. For example, one root vertex
and three extra vertices give two flags, distinguished by
whether the four-set belongs to the cover.

The \emph{root type} of a flag is the induced cover on its ordered
root. Assign a vector \(f_r(R,I)\) to each flag, using disjoint
coordinates for different root types. A product uses one root and
two disjoint extensions of size \(\ell_r\), so its order is \(r+2\ell_r\).
Table~\ref{tab:roots} lists the sizes used in the certificate.

\begin{table}[ht]
\centering
\caption{The flag vectors used in the certificate.}\label{tab:roots}
\begin{tabular}{@{}cccc@{}}
\toprule
Root size \(r\)&Extension size \(\ell_r\)&Order \(r+2\ell_r\)&Coordinates\\
\midrule
1&3&7&1\\
3&2&7&14\\
5&1&7&779\\
6&1&8&\(7{,}353\)\\
\bottomrule
\end{tabular}
\end{table}

For a cover \(A\) on at least \(r+2\ell_r\) vertices let
\[
 P_r(A)=\E_{R,I,J}
     \bigl[\langle f_r(R,I),f_r(R,J)\rangle\bigr].
\]
The average is over uniformly chosen disjoint sets \(R,I,J\)
of sizes \(r,\ell_r,\ell_r\) and a shared order of \(R\).
We call the contribution of a single coordinate a \emph{flag square}.
It is an average of products over two disjoint extensions and can
be negative on an individual cover. The following lemma gives
nonnegativity in expectation under an independent sampling model.

\begin{lemma}\label{lem:squares}
Let \(U\) be a random cover obtained from independent variables on
vertices, pairs and triples, identically distributed within each
size. Suppose membership of each four-set is given by the same
symmetric function of the variables on its vertices, pairs and
triples. Then \(\E[P_r(U)]\ge0\) for every \(r\) in
Table~\ref{tab:roots}.
\end{lemma}

\begin{proof}
Fix disjoint \(R,I,J\) of the prescribed sizes. Let \(\mathcal R\)
consist of the variables within \(R\) and the order of the root,
using independent randomness to break ties. Conditional on
\(\mathcal R\), the two flags use disjoint sets of remaining variables
and have the same law. Hence
\begin{equation}\label{eq:square}
 \E\bigl[\langle f_r(R,I),f_r(R,J)\rangle\mid\mathcal R\bigr]
     =\bigl\|\E[f_r(R,I)\mid\mathcal R]\bigr\|^2\ge0.
\end{equation}
Averaging proves the assertion.
\end{proof}

\subsection{The finite inequality}
For a cover \(U\) on eight vertices define its \emph{score} by
\begin{equation}\label{eq:score}
     S(U)=d(U)-\sum_{r\in\{1,3,5,6\}}P_r(U).
\end{equation}
Reversing membership of all four-sets through a fixed triple
preserves the parity of every five-set count, since a five-set
contains either zero or two of these four-sets.
Let \(\eqtypes\) consist of the eight-vertex covers from
Section~\ref{sec:giraud} and those obtained by one such reversal
at a triple lying entirely in one part. All are odd.
Proposition~\ref{prop:forced} explains why the single reversals
are also equality cases.

\begin{lemma}[Finite inequality]\label{lem:finite}
There are flag vectors with entries in \(10^{-7}\mathbb Z\) such that
every eight-vertex cover \(U\) satisfies
\[
     S(U)\ge\frac5{16}+\frac{\mathbf1_{\{U\notin\eqtypes\}}}{10^7}.
\]
On \(\eqtypes\) one has \(S(U)=5/16\).
\end{lemma}

We prove the lemma in Section~\ref{sec:check} using the vectors
in \cite{archive}, indexed as in Appendix~\ref{app:replay}.
For \(r=6\), only the 16 odd root types have nonzero vectors.
For every other six-vertex root, both the product and the squared
distance used in the verification vanish.

\subsection{Sampling with replacement}
Let \(D\) be a cover on \(n\) vertices. A position is one of the
eight vertices of the sampled cover, and its label is the vertex
of \(D\) assigned to it. Distinct positions may have the same label.
For \(j\le n\), let \(a_j=\prod_{i=0}^{j-1}(1-i/n)\) be the
probability that \(j\) independent uniform labels are distinct.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For \(n\ge8\), sample eight distinct vertices uniformly and let \(U\)
be their induced cover. Then \(\E[d(U)]=d(D)\). To bound the flag
products, first consider eight independent uniform labels. Define
four-set membership by inheritance from \(D\) for distinct labels
and by inclusion for repeated labels. This rule gives a cover:
a five-set either inherits its count from \(D\) or contains a four-set
with a repeated label. Lemma~\ref{lem:squares} applies to this
independent model. Conditioning on eight distinct labels recovers
the original sample. Each \(P_r\) is bounded by a constant depending
only on the fixed flag vectors, and the conditioning excludes an event
of probability at most \(\binom82/n\). Thus \(\E[P_r(U)]\ge -O(1/n)\).
Lemma~\ref{lem:finite} gives \(d(D)\ge5/16-O(1/n)\).
Together with Giraud's construction and \eqref{eq:complement}, this
proves \(\pi(\K)=11/16\).
\end{proof}

For an explicit finite bound we sample with replacement and
randomize membership on four-sets with repeated labels. This gives
exact density and parity formulas while keeping the expected flag
squares nonnegative. For example, for two four-sets meeting in a
triple, if \(q\) is their common membership probability conditional
on the data on that triple, the probability that both belong is
\(\E[q^2]\ge(\E[q])^2\).

\begin{lemma}[Sampling with replacement]\label{lem:sample}
For every cover \(D\) on \(n\ge5\) vertices there is a random cover
\(U\) on eight positions satisfying the hypotheses of
Lemma~\ref{lem:squares}, whose law is invariant under permutations
of the positions. For each four-set \(Q\) and five-set \(X\) of positions,
\[
 \Pr(Q\in U)=a_4d(D)+\frac{1-a_4}{2},
 \qquad
 \Pr\bigl(c_U(X)\ \text{is even}\bigr)=a_5p(D).
\]
\end{lemma}

\begin{proof}
Label the positions independently and uniformly by vertices of
\(D\). Each four-set initially inherits its membership from \(D\)
when its labels are distinct and is included when a label repeats.
For each triple of positions with a repeated label, independently
reverse the membership of every four-set through it with probability
\(1/2\). Each reversal preserves the parity of every five-set count.

A five-set with five distinct labels is unchanged. A five-set with
exactly four distinct labels has labels of the form \((a,a,b,c,d)\).
Three four-sets have a repeated label and the other two both
represent \(\{a,b,c,d\}\), so the initial count is
\(3+2\mathbf1_{\{\{a,b,c,d\}\in D\}}\), either three or five.
With fewer distinct labels the initial count is five. These counts
stay odd, so \(U\) is always a cover.

A four-set with a repeated label contains a triple with a repeated
label. Its final membership is therefore a fair bit conditional
on the labels. Conditional on \(j\) distinct labels, their set is
uniform among the \(j\)-sets of vertices of \(D\). Taking \(j=4\)
and \(j=5\) gives the two formulas.

The construction is symmetric in the positions and uses only
independent vertex labels and fair coins on triples of positions,
so the hypotheses of Lemma~\ref{lem:squares} hold.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Every cover in \(\eqtypes\) is odd, so
\(p(U)\le\mathbf1_{\{U\notin\eqtypes\}}\). For the random cover \(U\)
of Lemma~\ref{lem:sample}, Lemmas~\ref{lem:squares} and~\ref{lem:finite}
give
\[
 \E[d(U)]\ge \E[S(U)]\ge\frac5{16}+\frac{\E[p(U)]}{10^7}.
\]
The two probability formulas give
\[
 a_4d(D)+\frac{1-a_4}{2}
    \ge \frac5{16}+\frac{a_5p(D)}{10^7}.
\]
Dividing by \(a_4\) and using \(a_5/a_4=1-4/n\) gives
\eqref{eq:main}.
\end{proof}

Let \(\delta_n=n\bigl(5/16-T(n,5,4)/\binom n4\bigr)\).
Combining the expansion of \(F_n\) in Theorem~\ref{thm:finite} with
Mackey's construction of odd covers from Hadamard matrices
\cite[Proposition~7.1]{mackey} gives
\begin{equation}\label{eq:deficit}
 \frac34\le\liminf_{n\to\infty}\delta_n
       \le\limsup_{n\to\infty}\delta_n\le\frac98 .
\end{equation}
Thus the deficit in the minimum cover density has order \(1/n\).

\section{Verifying the certificate}\label{sec:check}

\begin{proof}[Proof of Lemma~\ref{lem:finite}]
We use the vectors in \cite{archive} and perform the calculation
in integer arithmetic.

\subsection{A squared-distance identity}
For a seven-vertex cover \(A\), choose a six-set \(R\) uniformly
from its vertex set \(V(A)\) and let \(\sigma\) be the root order.
Use the unique extension of \(R\) in both factors and let
\begin{equation}\label{eq:b}
 b(A)=d(A)-\sum_{r\in\{1,3,5\}}P_r(A)
       -\E_{R,\sigma}\bigl[\|f_6(R,V(A)\setminus R)\|^2\bigr].
\end{equation}
Let \(U_i\) be the deletion of \(i\) from an eight-vertex cover \(U\),
and let \(b_i=b(U_i)\). For \(i\ne j\), take
\(R=V(U)\setminus\{i,j\}\) and set
\[
 L_{ij}=\frac17\,\E_\sigma
       \bigl[\|f_6(R,\{i\})-f_6(R,\{j\})\|^2\bigr].
\]
Both vectors use the same order of the common six vertices.
Each \(b_i\) uses the same extension in both factors of the
six-root product. The correction \(L_{ij}\) measures how much the
two extensions differ. Adding it replaces the two squared norms by
the inner product of the two extensions with its proper coefficient.
Thus
\begin{equation}\label{eq:distance}
 8S(U)=\sum_i b_i+\sum_{i<j}L_{ij}.
\end{equation}
Averaging over the eight deletions preserves each term of
\eqref{eq:score} that uses at most seven vertices. The six-root terms in
\(\sum_i b_i\) contribute
\[
 -\frac17\sum_{i\ne j}\E_\sigma
    \bigl[\|f_6(V(U)\setminus\{i,j\},\{j\})\|^2\bigr],
\]
where the sum is over ordered pairs. Expanding the squares in
\(\sum_{i<j}L_{ij}\) cancels this sum. Each remaining inner product
has coefficient \(-2/7=-8/\binom82\), giving \(-8P_6(U)\).

\subsection{Enumerating the deletions}\label{sec:census}
Complementing each four-set \emph{within the vertex set} turns a
family of four-sets on six vertices into a graph. The count on
the five-set omitting \(v\) is the degree of \(v\). Thus covers
correspond to graphs with no isolated vertex, and odd covers to
graphs with all degrees odd. On seven vertices the complements
are triples. The count on the five-set omitting \(u,v\) is the
number of triples containing \(\{u,v\}\). Thus every pair must be
covered, an odd number of times in the odd case.

There are 122 six-vertex covers up to isomorphism, of which 16
are odd. On seven vertices there are \(3{,}908{,}438\) classes,
of which 423 are odd, and \(19{,}199{,}206{,}747\) labelled covers.
Appendix~\ref{app:counts} gives an independent check of the counts.

The verifier represents a family of four-sets by a \emph{word}, an
integer whose bits record membership in the order specified in
Appendix~\ref{app:words}. To find the representatives, it enumerates
the \(2^{15}\) words on six vertices and keeps the least word of each
cover over all vertex orders. For each representative it adjoins a
seventh vertex.
Its link is a word on the 20 triples of the six-set. A link is legal
exactly when every four-set outside the cover on the six-set contains
a triple in the link. This tests every five-set through the new vertex.

The lexicographically least pair of six-vertex word and link word
over all vertex orders identifies the class of a seven-vertex cover.
After computing \(b(A)\) for each representative \(A\), the verifier
indexes its class under every pair of words obtained by choosing a
last vertex and ordering the other six to give their least word.
It checks
that every legal link over each of the 122 representatives receives
exactly one class. This supplies all the \(b_i\) needed
in~\eqref{eq:nonnegative}.

\subsection{Pruning the extensions of a deletion}
Let \(t=5/16+10^{-7}\). We enumerate the covers with \(S(U)<t\)
up to relabelling, allowing repetitions. Choose a vertex minimizing
\(b_i\), label it \(7\), and order its deletion \(U_7\) as a fixed
representative on \(0,\ldots,6\). Let \(b=b_7\).
Equation~\eqref{eq:distance} becomes
\begin{equation}\label{eq:nonnegative}
 8S(U)=8b+\sum_{i<7}\underbrace{(b_i-b+L_{i7})}_{C_i}
              +\sum_{i<j<7} L_{ij}.
\end{equation}
All terms after \(8b\) are nonnegative, so \(S(U)<t\) forces
\(b<t\) and \(b\le b_i<8t-7b\) for \(i<7\).

The 35 unknown bits form the \emph{link} of \(7\), one bit per
triple of \(0,\ldots,6\). The 20 bits avoiding \(i\) determine
\(U_i\) and hence \(C_i\). Given a partial assignment, minimize
\(C_i\) over the completions of these 20 bits for which \(U_i\)
is a cover and \(b\le b_i<8t-7b\). Call the minimum \(m_i\),
taking \(+\infty\) if there is no such completion. Even if the
seven minima are incompatible, any cover sought must satisfy
\begin{equation}\label{eq:prune}
          8S(U)\ge 8b+\sum_{i<7}m_i.
\end{equation}

\begin{lemma}[Pruning guarantee]\label{lem:pruning}
Every eight-vertex cover \(U\) with \(S(U)<t\) has a labelling
that survives the pruning rule \eqref{eq:prune}.
\end{lemma}

\begin{proof}
Label a vertex minimizing \(b_i\) by \(7\), and label the other
vertices so that \(U_7\) is the chosen representative of its
class. For every prefix of the link of \(7\), the actual link
provides a feasible completion in each minimum \(m_i\). Hence
\(8b+\sum_{i<7}m_i\le 8S(U)<8t\), and the search retains the
prefix. The same argument applies when the minimum \(b_i\) is tied.
\end{proof}

The search tries both values of the next bit whenever the bound
is below \(8t\). At a retained full assignment all eight deletions
are covers, so \(U\) is a cover because every five-set lies in
a deletion. The minima are then the actual \(C_i\), and the
remaining 21 distances in \eqref{eq:nonnegative} give the score.
The verifier stops adding them if the sum reaches \(8t\).

For each \(U_7\) with \(b<t\), the verifier builds seven tables.
Table \(i\) contains the \(2^{20}\) values of \(C_i\), with
\(+\infty\) for illegal links or scores outside the indicated
interval. It reads the 35 bits from most to least significant so
that restricting a prefix to triples avoiding \(i\) gives a prefix
in the order used by table \(i\). For each such prefix the verifier
stores the smaller of the two minima for its one-bit extensions.
Seven lookups give the bound~\eqref{eq:prune}.

\subsection{Results}
The prefix count in Table~\ref{tab:results} includes the empty
and full prefixes whenever the bound is less than \(8t\).

\begin{table}[ht]
\centering
\caption{Enumeration of extensions below the cutoff \(t=5/16+10^{-7}\).}
\label{tab:results}
\medskip
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lr@{}}
\toprule
Choices of \(U_7\) & \(1{,}495\)\\
Prefixes retained & \(2{,}658{,}404{,}141\)\\
Full assignments retained & \(146{,}622{,}927\)\\
Full assignments with \(S(U)<t\) & \(176\)\\
Isomorphism classes among these & \(72\)\\
\bottomrule
\end{tabular}
\end{table}

Every score below \(t\) is exactly \(5/16\).
To identify the resulting classes, take both parts consecutive
with sizes \(a,8-a\), \(0\le a\le4\). For every binary
\(a\times(8-a)\) matrix generate the cover of
Section~\ref{sec:giraud}. For each triple in either part,
also generate the cover obtained from it by a single reversal.
The construction gives 22 classes and the reversals add 50.
Taking all \(8!\) relabellings of one representative per class gives
the same set of \(352{,}293\) labelled covers as the search.
\end{proof}

\section{The equality cases and the search}\label{sec:equality}

This section explains how we found the certificate. In the proof
the certificate enters only through the final vectors and their
verification in Section~\ref{sec:check}.

\begin{proposition}\label{prop:forced}
If the flag vectors in \eqref{eq:score} give \(S(U)\ge5/16\)
on every eight-vertex cover, then \(S(U)=5/16\) on \(\eqtypes\).
\end{proposition}

\begin{proof}
We use Mackey's perturbation \cite[Section~3]{mackey}.
In the random construction of Section~\ref{sec:giraud} on eight
vertices, independently mark each triple with probability \(s\).
For every marked triple lying in one part, reverse membership of
all four-sets containing it. Every five-set count stays odd.

A four-set in one part now belongs to the cover when an even
number of its four triples are marked. A \(3+1\) four-set belongs
when its unique triple in one part is marked, and a \(2+2\)
four-set is unchanged. Hence
\begin{equation}\label{eq:mark}
 \E[d(U)]=\frac18\,\frac{1+(1-2s)^4}{2}+\frac s2+\frac3{16}
        =\frac5{16}+\frac32s^2-2s^3+s^4 .
\end{equation}
Apply Lemma~\ref{lem:squares} to the part labels, independent bits
on all pairs (used only across the parts) and triple marks. Then
\(0\le\E[S(U)-5/16]\le\E[d(U)]-5/16=O(s^2)\).
As \(s\downarrow0\), the probability of each unmodified example
is bounded away from zero, and that of each single reversal is at
least a positive constant times \(s\). The nonnegative excess
must vanish on both families.
\end{proof}

The same calculation bounds the expected square of every
conditional mean in \eqref{eq:square} by \(O(s^2)\).
For each choice of root data with at most one mark the limiting
conditional mean is therefore zero. This gives linear equations
for the flag coordinates. For one root at \(s=0\), the conditional
membership probability is \(5/16\) in either part. The two flag
values satisfy \(11f(0)+5f(1)=0\).

We projected a numerical solution with target about \(0.31248675\)
onto this subspace. We temporarily shifted the equality targets to
match the projection and reduced the shifts to zero by projected
Newton steps. After each exhaustive scan we added violated
inequalities, following the application of the cutting-plane method
to flag algebras by Jeong et al.~\cite{jeong}.
We rounded within the subspace to multiples of \(10^{-7}\) and
restored the 72 equalities by adding flag squares. Once the
additional coordinates are fixed, their multiplicities solve a
linear system in nonnegative integers. If a coordinate \(f\) has
multiplicity \(m\), write \(m=\sum_i a_i^2\) with integer \(a_i\).
Appending the coordinates \(a_i f\) contributes
\(\sum_i a_i^2 f(R,I)f(R,J)=m f(R,I)f(R,J)\), so these scaled
coordinates implement the same correction as \(m\) copies of \(f\).

\section{Stability near the minimum}\label{sec:stability}

\begin{proof}[Proof of Theorem~\ref{thm:stability}]
By \eqref{eq:main}, \(p(D)=O(\Delta)\). To construct a nearby odd cover,
fix a vertex \(v\) and colour each
triple containing \(v\) with bit zero. For each other triple \(J\),
let its bit be \(1-\mathbf1_D(J\cup\{v\})\). Let \(D_v\) consist of
the four-sets whose four triple bits have even sum. Each triple
in a five-set occurs in two of its four-sets, so \(D_v\) is odd.

By construction \(D_v\) agrees with \(D\) on all four-sets through
\(v\). On any five-set \(X\) through \(v\) the only possible
disagreement is therefore on \(X\setminus\{v\}\). Since \(D_v\)
is odd, this disagreement occurs exactly when \(c_D(X)\) is even.
The counts on five-sets through \(v\) force the membership of
every four-set avoiding \(v\) in an odd cover agreeing with \(D\)
through \(v\). Thus \(D_v\) is the unique such cover.
If \(D\) is odd then \(D=D_v\), which identifies odd covers
with the even four-sets of Mackey's triple colourings.

A five-set with even count \(j\) therefore accounts for \(5-j\)
additions and \(j\) deletions as \(v\) varies. If \(N_j\) denotes
the number of five-sets of count \(j\), then
\[
 \sum_{v\in V}\bigl(|D_v|-|D|\bigr)=N_2-3N_4,\qquad
 \sum_{v\in V}|D_v\mathbin{\triangle}D|=5(N_2+N_4).
\]
Since \(N_2+N_4=\binom n5 p(D)\), for some \(v\) the fraction of
changed four-sets is at most \((n-4)p(D)/n\). Hence
\(d(D_v)\le 5/16+O(\Delta)\).

Mackey's edit stability theorem \cite[Theorem~1.3]{mackey} gives
a two-part colouring after pair switches and recolouring
an \(O(\sqrt\Delta)\) fraction of the triples. A pair switch
changes all triple bits through a pair and preserves every four-set
parity. Changing a fraction \(\eta\) of the triples affects at
most a fraction \(4\eta\) of the four-sets, by counting the four
triples in each four-set. The resulting cover is a cover from
Section~\ref{sec:giraud} by \cite[Section~2]{mackey}, giving the claimed bound.
\end{proof}

\appendix
\section{Replaying the verification}\label{app:replay}

The archive \cite{archive} contains the integer tables and a
C++20 verifier. The verifier reads only the tables. It regenerates
the cover classes, the bounds on partial assignments and the
equality cases. In the extracted \code{replay} directory run
\begin{verbatim}
c++ -std=c++20 -O3 verify.cpp -o verify
xz -dc certificate.txt.xz | ./verify
\end{verbatim}
The last line should be \code{PASS}. The verification took about three
minutes on a laptop with an Apple M2 Max chip and 64 GB of RAM.
The independent count in
Appendix~\ref{app:counts} takes less than a second on the same machine
after compilation.
\begin{verbatim}
c++ -std=c++20 -O3 counts.cpp -o counts
./counts
\end{verbatim}
The SHA-256 digest of \code{certificate.txt.xz} is
\begin{center}
\small\ttfamily
ca7de0d78a51b2ade278eb4d96353a724443fbab4a9eea2da7a7c2b011ea6602
\end{center}

\subsection{Reading the flag vectors}\label{app:words}
Number the vertices from zero and list subsets \(Q\) of a given size
by increasing \(\sum_{i\in Q}2^i\) (colexicographic order).
The \emph{word} of a family of such subsets is the integer whose
successive bits record membership in this list, starting with the
least significant bit. The \emph{least word} is the minimum over
all vertex orders. To order a root \(R\), choose uniformly among
the vertex orders giving its least four-set word \(k\).

For the flag on \(R\) and its \(\ell_r\) new vertices, place the
new vertices last in any order. The first \(\binom r4\)
four-set bits are the root word. Read the remaining
\[
                  \lambda=\binom{r+\ell_r}4-\binom r4
\]
bits as a new word \(w\) starting at bit zero. For one new vertex,
\(w\) is precisely its link. At \(r=3\), interchanging the two
new vertices interchanges the two lowest bits of \(w\), and the
verifier checks that this leaves the vector index unchanged.

The decompressed file consists of 23 blocks of whitespace-separated
decimal integers in increasing order of \((r,k)\).
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
\(r\)&\(\lambda\)&Root words \(k\) in the file\\
\midrule
1&1&\(0\)\\
3&5&\(0\)\\
5&10&\(1,3,7,15,31\)\\
6&20&Least words of the 16 odd six-vertex covers\\
\bottomrule
\end{tabular}
\end{center}
A block begins with \(r,k,N,h\), followed by a table of \(2^\lambda\)
indices in \(\{0,\ldots,N-1\}\), then \(N\) vectors of \(h\)
integers each. Look up \(w\) in the table and take the vector at
that index divided by \(10^7\). Different blocks use disjoint
coordinates. Missing blocks give the zero vector. Entries for flags
that are not covers are never used.

For each six-vertex root the verifier stores, for every legal link,
the list of its vector indices under all automorphisms of the
root in a fixed order. Two links giving identical lists have the
same squared norm and the same distance to each other link.
In tabulating distances one may send the first
link to an orbit representative provided that the same permutation
is applied to the second. This permutes the terms of the common
average.

\subsection{Integer arithmetic}
Let \(B=10^{14}\) and \(M=7!\,B\). Evaluate \(8S\) in units of
\(1/M\). The numbers of unordered splits into a root and two
extensions of a seven-set are \(70,105,21\) for \(r=1,3,5\),
respectively. The numbers of minimizing orders of the root are
\(1,6,(5-c)!\,c!\), respectively, where \(c=c_D(R)\) for \(r=5\).
In each case the product of the two counts divides \(7!\).
For a six-set the number of minimizing orders is the order of
its automorphism group and divides \(6!\). Together with
\(7!/\binom74=144\), these facts show that \(Mb_i\) and \(ML_{ij}\)
are integers. The two comparison values are \(8M\cdot5/16\)
and \(8Mt\), also integers.

The verifier uses signed 64-bit arithmetic. It checks
\(h\le1{,}024\) and absolute coordinate numerators
at most \(3\cdot10^7\). A dot product of numerator vectors therefore
has sum of absolute terms at most \(9{,}216B\).
The squared norms after division are checked to be at most one
for \(r=1,3\) and six for \(r=5,6\). Thus the absolute contributions
to \(Mb_i\) sum to at most \((1+1+1+6+6)M=15M\), and
\(0\le ML_{ij}\le24M/7<4M\).

Before the search, the verifier checks \(|b(A)|\le2\) for every
seven-vertex representative. Equation~\eqref{eq:nonnegative} starts
at \(8Mb\), of absolute value at most \(16M\). The test
\(8Mb+M(b_i-b)<8Mt\) has left side \(M(7b+b_i)\), also bounded
in absolute value by \(16M\). Each finite table entry lies between
zero and \(8M\). Refining a prefix can only increase a minimum.
The program tests against \(8Mt<3M\) after each addition and checks
for an empty entry before doing arithmetic. The running sum stays
within the signed 64-bit range because \(16M<2^{63}-1\).

\section{Independent count of small covers}\label{app:counts}

We use the complements described in Section~\ref{sec:census} to
check the six- and seven-vertex counts independently.

Fix a permutation of the vertices. Its orbits on vertices (for six
points) or pairs (for seven) form a set \(\mathcal O\). A fixed
family is a union of orbits of blocks, where blocks are pairs or
triples, respectively. For \(Y\subseteq\mathcal O\), let \(a(Y)\)
count the block orbits covering only members of \(Y\). By
inclusion--exclusion the number of fixed covers is
\[
 \sum_{Y\subseteq\mathcal O}(-1)^{|\mathcal O|-|Y|}2^{a(Y)}.
\]
For odd covers use the matrix over \(\mathbb F_2\) whose entry
in row \(O\) and column \(P\) counts the blocks of orbit \(P\)
containing a fixed representative of \(O\). On six vertices each
vertex lies in five pairs. On seven vertices each pair lies in five
triples. In both cases the all-ones vector solves the parity equations.
If the matrix has \(q\) columns and rank \(\rho\), there are
\(2^{q-\rho}\) fixed odd covers.

The identity permutation gives the labelled counts. Within each
isomorphism class on \(n\) vertices the stabilizer sizes sum to
\(n!\). By Burnside's lemma, the number of classes is the average
number of covers fixed by a permutation. The program
\code{counts.cpp} in \cite{archive} evaluates the formulas once
per cycle type.

\section*{Acknowledgments}
The author thanks Teddy Liu for offering model intelligence and computing
resources on a related problem, which provided the reduction to odd covers
in Section~\ref{sec:stability}.

\section*{Use of artificial intelligence}
OpenAI Codex (\code{gpt-6.3-astra}) developed the certificate argument,
found the certificate, wrote and ran the verification programs
and drafted this manuscript. Work with DeepSeek V4.1 Flash
through Open Math OS assisted with the shared-root calculations
and the edit count used in the stability proof.
Additional Codex agents checked the mathematics and performed
separate computations. These checks were AI-assisted and do not
constitute independent human peer review or formal verification
in a proof assistant.

\end{document}